\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Full-Dimensional Exceptional Shift Sets in the Fully Inhomogeneous p-Adic Littlewood Problem},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\Zp}{\mathbb Z_p}

\newcommand{\TT}{\mathbb T}

\newcommand{\nnorm}[1]{\left\|#1\right\|}

\title[Full-Dimensional Shift Sets for \texorpdfstring{$p$}{p}-Adic Littlewood]{Full-Dimensional Exceptional Shift Sets in the Fully Inhomogeneous \texorpdfstring{$p$}{p}-Adic Littlewood Problem}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For every prime $p$ and any rapidly growing integer sequence with $n_1=4$ and $n_{i+1}\ge n_i^2$, we prove that the irrational Liouville slope $\alpha=\sum_{i\ge1}p^{-n_i}$ admits a set $B_p(\alpha)\subset\TT\times\Zp$ of exceptional shift pairs $(\delta,\kappa)$ satisfying $\inf_{q\in\Z\setminus\{0\}}|q|\,\|q\alpha+\delta\|\,|q+\kappa|_p>0$ of full Hausdorff dimension two. More strongly, for any countable list of such slopes at a fixed prime, $B_p(\alpha)$ contains a Cartesian product $D_\alpha\times K$ of two Hausdorff-dimension-one sets, and for $n_i=2^{2^i}$ an explicit computable shift $\kappa$ achieves the uniform bound $1/(384p^8)$. The proof is completely elementary and adapts Moshchevitin's lacunary product estimate to one real slope and a shifted $p$-adic factor across every valuation, including $p=2$.
\end{abstract}

\maketitle

\section{Statement}
Let $\TT=\R/\Z$, use $\|x\|$ for real distance to the nearest integer,
and normalize $|p|_p=p^{-1}$. On $\TT\times\Zp$ use the maximum of
the circle metric and the $p$-adic metric. Set
\[
 B_p(\alpha)=\left\{(\delta,\kappa)\in\TT\times\Zp:
 \inf_{q\in\Z\setminus\{0\}}|q|\,\|q\alpha+\delta\|\,|q+\kappa|_p>0\right\}.
\]
\begin{theorem}\label{ce}
Fix a prime $p$ and any integer sequence with
$n_1=4$ and $n_{i+1}\ge n_i^2$. Put
\[
 \alpha=\sum_{i\ge1}p^{-n_i},\qquad
 \delta_0=-(1+\alpha)/p\pmod1 .
\]
Then $\alpha$ is irrational, $\dim_{\rm H}B_p(\alpha)=2$, and
\[
 \dim_{\rm H}\{\kappa:(\delta_0,\kappa)\in B_p(\alpha)\}=1 .
\]
For $n_i=2^{2^i}$, the digit algorithm in Section~\ref{choice} with
$L=3$ and the least admissible extension gives a computable $\kappa$
with
\[
 |q|\,\|q\alpha+\delta_0\|\,|q+\kappa|_p
                 \ \ge\ \frac{1}{384p^8}\qquad(0\ne q\in\Z).
\]
For every slope in the theorem, $B_p(\alpha)$ contains a Cartesian
product of two sets of Hausdorff dimension one (Theorem~\ref{rectangle}).
\end{theorem}

\noindent The digits of $\alpha$ have infinitely many ones separated
by gaps tending to infinity, proving irrationality. Distinct sequences
give distinct slopes. The rational truncations also give Liouville
approximation since $n_{i+1}/n_i\to\infty$.

\paragraph{Which assertion fails.}
The example disproves the assertion that every irrational real slope
works for every pair of shifts. The almost-everywhere and quadratic
irrational results of Aka, Gorodnik, Vishe and Yifrach~\cite{AGVY}
are consistent with this. Our real shift is essential to the construction.
These slopes satisfy the zero-liminf assertion with the real shift
zero for every $\kappa$, simply by taking $q=p^{n_i}$. A companion paper by the author on the question of Bugeaud, Drmota, and de Mathan uses different,
badly approximable slopes with real shift zero.

\paragraph{Relation to the real construction.}
Moshchevitin~\cite[Lemma 1]{Mos} used a product inequality to obtain
counterexamples involving two \emph{real} slopes. Moshchevitin and
Shulga~\cite[\S5]{MS} allowed a range of real perturbations of the shifts.
We adapt these ideas to one real slope and a shifted $p$-adic factor.
The real product inequality is included below. Our additional
construction must handle a scale depending on $q$. If
$k=v_p(q+\kappa)$, the estimate has to start with the first denominator
$p^{n_i}$ above $p^k$. The two conditions at that scale reduce to
avoiding two short intervals on the real circle when extending a
$p$-adic digit string. We enforce them only at regularly spaced positions
and propagate between positions, which also works for the binary alphabet.

\section{The real shifts and the product estimate}
Write $n_0=0$, $\alpha_0=0$ and
$\alpha_j=\sum_{i=1}^j p^{-n_i}$ for $j\ge1$. Here $\alpha_0$ denotes
a truncation, while $\delta_0$ in Theorem~\ref{ce} denotes the stated
real shift. For $j\ge2$ choose freely digits $e_m\in\{0,\dots,p-1\}$
in the indicated range and put
\begin{equation}\label{digits}
 \theta_1=0,\qquad
 \theta_j=\sum_{m=n_{j-1}+j+3}^{n_j-n_{j-1}-1}e_m p^{-m},
 \qquad \Theta_j=\sum_{i=1}^j\theta_i,\qquad \Theta_0=0 .
\end{equation}
Set $\Theta=\sum_{j\ge1}\theta_j$ and
$\delta=-(1+\alpha)/p-\Theta$ modulo one.
Taking all $e_m=0$ gives the single-shift statement.

For each integer $q$ put $Y=q-1/p$. Define, for $j\ge1$,
\[
 u_j=\nnorm{\frac{Y}{p^{n_j}}},\qquad
 x_j=\nnorm{\alpha_jY-1/p-\Theta_j},\qquad x_0=1/p .
\]
Then $x_j\to\|q\alpha+\delta\|$. For all $j\ge1$,
\begin{equation}\label{min}
 x_j\ge p^{-n_j-1}.
\end{equation}
Indeed $A_j=p^{n_j}\alpha_j\equiv1\bmod p$. Multiplication of the
expression inside the norm by $p^{n_j+1}$ gives an integer congruent
to $-1$ modulo $p$, including after subtracting the perturbations.

For $j\ge2$ let $T_j=p^{n_j-n_{j-1}}$ and
\[
 \lambda_j=p^{n_{j-1}+1}\left(\theta_j+\frac1{2T_j}\right),
 \qquad \lambda_1=0 .
\]
The spacing of exponents gives $T_j\theta_j\in p\Z$ and
$0\le\theta_j<p^{-n_{j-1}-j-2}$. Also $n_j\ge3n_{j-1}$.
Consequently
\begin{equation}\label{loss}
 \sum_{j\ge2}\lambda_j\le
 \sum_{j\ge2}p^{-j-1}+\tfrac12\sum_{m\ge4}p^{1-m}
 \ \le\ \tfrac38,\qquad \prod_{j\ge1}(1-\lambda_j)\ge\tfrac58.
\end{equation}

\begin{lemma}\label{propagate}
For each $q\in\Z$ and $j\ge2$,
\[
 p^{n_j}u_j x_j\ge(1-\lambda_j)p^{n_{j-1}}u_{j-1}x_{j-1}.
\]
\end{lemma}
\begin{proof}
The difference between the two arguments defining $x_j$ and $x_{j-1}$
is $Y/p^{n_j}-\theta_j$. Thus
$u_j+x_j\ge x_{j-1}-\theta_j$.
The number $T_j(\alpha_{j-1}Y-1/p-\Theta_{j-1}-\theta_j)$
is integral, since $n_j-n_{j-1}\ge n_{j-1}+1$ and $T_j\theta_j$
is integral. Hence after multiplying the arguments of $u_j$ and $x_j$
by $T_j$ both distances to the nearest integer equal $u_{j-1}$.
In particular both $u_j$ and $x_j$ are at least $w=u_{j-1}/T_j$.
Now
\[
 u_jx_j\ge w(u_j+x_j-w)\ge
 \frac{u_{j-1}}{T_j}\left(x_{j-1}-\theta_j-\frac1{2T_j}\right).
\]
The first inequality is $(u_j-w)(x_j-w)\ge0$.
Apply~\eqref{min} and multiply through by $p^{n_j}$.
\end{proof}

\section{Choosing one shift for every valuation}\label{choice}
We construct $r\in\Zp$ and set $\kappa=-r$. A length-$k$ prefix
means the residue $r_k\in\{0,\dots,p^k-1\}$ of $r$ modulo $p^k$,
so digits are chosen from the lowest power up. Let $i=i(k)$ be the
least positive index with $n_i\ge k$, including $i(0)=1$.
For every $k\ge0$ define the two real distances
\begin{align}
 U_k&=\nnorm{\frac{r_k-1/p}{p^k}},\label{U}\\
 V_k&=\nnorm{p^{n_i-k}\left(\alpha_i(r_k-1/p)-1/p-\Theta_i\right)}.
 \label{V}
\end{align}
Replacing $r_k$ by any integer congruent to it modulo $p^k$ preserves
both distances. For $V_k$ this follows from integrality of $A_i$.
In particular $U_0=V_0=1/p$.

\begin{lemma}\label{phase}
For every integer $L\ge3$, put
\[
 c_0=\frac1{8p},\qquad a=c_0 p^{-L},\qquad P=p^L .
\]
There is a tree of choices of $r$ such that
\[
             U_k\ge a,\qquad V_k\ge a\qquad(k\ge0)
\]
on every infinite branch. Each retained prefix at length a multiple
of $L$ has at least $P/2$ retained extensions by $L$ digits.
\end{lemma}
\begin{proof}
Starting from the empty prefix, at each checkpoint $k=L,2L,\dots$
try all $P$ extensions
\[
        r_k=r_{k-L}+j p^{k-L},\qquad 0\le j<P .
\]
Keep exactly those for which $U_k,V_k\ge c_0$. As $j$ varies, the
first argument in~\eqref{U} progresses by $1/P$ and the second
in~\eqref{V} by $A_i/P$. Since $A_i$ is a unit modulo $p$, each
runs through a translate of the equally spaced $P$-point grid on
the circle. Each condition discards at most $2c_0P+1$ extensions.
At least $P-4c_0P-2\ge P/2$ remain. No independence assumption on
the two tests is used.

For $k\ge1$, the inequality $\|pt\|\le p\|t\|$ gives
$U_k\ge U_{k-1}/p$. If $i(k)=i(k-1)$ the same holds for $V$ by
the congruence property. At a change of index, $k=n_{i-1}+1$ with
$i\ge2$. In this case
\[
 p^{n_i-k}\left(\alpha_{i-1}(r_k-1/p)-1/p-\Theta_{i-1}
                                  -\theta_i\right)\in\Z .
\]
Indeed $n_i-k\ge n_{i-1}+1$, and the extra power of $p$ in
$T_i\theta_i$ handles the last term. The remaining term in~\eqref{V}
is exactly $(r_k-1/p)/p^k$, giving $V_k=U_k$ at that position.
It follows by induction from each checkpoint, starting at zero, that
$\min(U_k,V_k)\ge c_0p^{-L}$ everywhere.
\end{proof}

The algorithm can take the least successful $j$ at each stage when
the real digits are specified. For the explicit example these are
finite rational comparisons. No branch produces an ordinary integer
$r$, since in that case $U_k=\|(r-1/p)/p^k\|$ would tend to zero.

\section{A uniform lower bound}
Fix any branch and any $q\in\Z\setminus\{0\}$. Since $r\notin\Z$,
the number $k=v_p(q-r)$ is a finite nonnegative integer. Put $i=i(k)$.
By congruence and Lemma~\ref{phase},
\begin{equation}\label{twolow}
 p^{n_i-k}u_i\ge U_k\ge a,\qquad p^{n_i-k}x_i\ge V_k\ge a .
\end{equation}
Here $\|mt\|\le m\|t\|$ for positive integers $m$ suffices.
We also have $x_{i-1}\ge a$. This is immediate if $i=1$.
Otherwise $k>n_{i-1}$, so $q\equiv r_{n_{i-1}}\bmod p^{n_{i-1}}$
and
\[
 x_{i-1}=V_{n_{i-1}}\ge a .
\]
This use of the preceding endpoint is the reason that the two
conditions were imposed at \emph{every} depth.

The triangle inequality and~\eqref{min} now give
\[
 u_i+x_i\ge x_{i-1}-\theta_i
          \ge (1-\lambda_i)x_{i-1}\ge (1-\lambda_i)a ,
\]
where $\theta_1=\lambda_1=0$ handles the first index.
The larger of $u_i,x_i$ is at least half this bound. For the smaller
one use~\eqref{twolow}, giving
\[
 p^{n_i-k}u_i x_i \ge (1-\lambda_i)a^2/2 .
\]
Apply Lemma~\ref{propagate} from $i+1$ onwards. For this fixed $q$,
$p^{n_j}u_j=|Y|$ once $p^{n_j}>2|Y|$. By~\eqref{loss}, passage to
the limit yields
\[
 p^{-k}|Y|\cdot\|q\alpha+\delta\|
 \ \ge\ \frac{a^2}2\prod_{j\ge i}(1-\lambda_j)
 \ \ge\ \frac{5a^2}{16}.
\]
Finally $|Y|\le(1+1/p)|q|\le 3|q|/2$, so for every such integer,
\begin{equation}\label{bound}
 |q|\,\|q\alpha+\delta\|\,|q+\kappa|_p
 \ \ge\ \frac{5a^2}{24}\ >\ \frac{a^2}{6}.
\end{equation}
For $L=3$, $a^2/6=1/(384p^8)$. The argument includes both signs and
the valuations zero and $n_i$.

\section{Size of the exceptional sets of shifts}
\begin{proof}[Completion of Theorem~\ref{ce}]
For each fixed admissible $\Theta$, give each retained extension in
Lemma~\ref{phase} equal conditional weight. A ball of radius $p^{-m}$
specifies the first $m$ digits, so its mass is at most
\[
 (P/2)^{-\lfloor m/L\rfloor}
 \le (P/2)\,p^{-m d_L},\qquad d_L=1-\frac{\log 2}{L\log p}.
\]
This bound is uniform in $\Theta$. Reflection $r\mapsto-r$ preserves
the $p$-adic metric. The mass distribution principle and $L\to\infty$
give Hausdorff dimension one for the allowed $\kappa$ at each such
$\Theta$, in particular at $\Theta=0$.

The allowed real perturbations also have Hausdorff dimension one.
In~\eqref{digits} the free places have asymptotic density one.
To check the possible dips, at the beginning of block $j$ the preceding
free block alone has length
$n_{j-1}-2n_{j-2}-O(j)=n_{j-1}-o(n_{j-1})$, and the new block starts
at $n_{j-1}+O(j)$. The proportion of free places increases within
each block and decreases across each intervening gap. This proves the
density claim. Independent uniform choices at the free places give
mass $\le C_d h^d$ on every real interval of length $h$ for each $d<1$,
by covering with a bounded number of adjacent base-$p$ cylinders of
comparable length. Translation and reflection modulo one preserve this
estimate up to a fixed factor.

First sample the real digits by that law and then the conditional
$p$-adic digits by the preceding tree law at a fixed $L$. This defines
a probability measure since every finite choice uses only finitely
many real digits. A ball of radius $h$ in the maximum metric has
mass at most $C_{d,L}h^{d+d_L}$ by the uniform conditional estimate.
It is supported on the closed set defined by the lower bound
$a^2/6$ in~\eqref{bound}. Taking $d\uparrow1$ and $L\to\infty$
gives dimension at least two. The product space has dimension at most
two by covering it with $p^{2m}$ products of intervals and residue
classes of diameter at most $p^{-m}$.
\end{proof}

\section{Independent choices of the two shifts}\label{cart}
\begin{theorem}\label{rectangle}
For any countable list of the slopes in Theorem~\ref{ce} at a single
prime, there is a common set $K\subset\Zp$ and, for each listed slope
$\alpha$, a set $D_\alpha\subset\TT$, all of Hausdorff dimension one,
such that
\[
                  D_\alpha\times K\ \subset\ B_p(\alpha).
\]
Each $D_\alpha$ includes the corresponding $\delta_0$. For a single
slope $K$ may include the least-extension shift with $L=3$.
The lower bound may depend on the slope and the shifts.
\end{theorem}
\begin{proof}
List the slopes with indices $h\ge1$, repeating if finite. For each
$L\ge3$ coprime to five, construct a single tree for $\Theta=0$.
At the end of the $m$th block of $L$ digits impose the tests of
Lemma~\ref{phase} for the slope with index $h=1+v_2(m)$.
There are at least $p^L/2$ choices at every step. The union $K$ of
the reflected trees over these $L$ has dimension one by the previous
argument. If there is only one slope, this includes its original
least-extension shift.

For a power $H=5^s\ge25$, restrict the allowed real perturbations
in~\eqref{digits} by requiring zeros in the five places immediately
after each index $0,H,2H,\ldots$. This costs at most a proportion
$5/H$ of all places. The same digit measure gives dimension at least
$1-5/H$ for the real shifts so obtained. Let $D_\alpha$ be their
union over $H$, which has dimension one.

Fix $h,L,H$ and a pair from the corresponding sets. Inside each
integer interval $n_{i-1}<k\le n_i$ of the chosen slope use checkpoints
satisfying
\[
    k\equiv 2^{h-1}L\pmod{2^h L},\qquad k\equiv n_i\pmod H .
\]
These form one residue class modulo $J=2^hLH$ by coprimality. The
first congruence enforces the unperturbed tests for this slope.
The second makes $d=n_i-k$ a nonnegative multiple of $H$.
The perturbation changes the argument in~\eqref{V} by $-p^d\Theta_i$
whose distance to an integer is at most $p^{-5}\le 1/(16p)$.
Thus both tests for the perturbed pair are at least $1/(16p)$
at these checkpoints and at zero.

The gaps between checkpoints, including the first gap from zero, are
bounded by a finite $G$. Indeed all sufficiently late intervals have
length at least $J$, and in each of them the first and last selected
positions are within $J$ of the ends. Across a boundary the gap is at
most $2J$. The finitely many earlier intervals cause only a finite
initial delay. Lemma~\ref{phase}'s propagation, including the reset at
each index change, now gives the tests at all depths with
$a=p^{-G}/(16p)$. Apply~\eqref{bound}.
\end{proof}

\section{Explicit data and scope}
For the least-extension construction in the theorem with $L=3$ and
$\Theta=0$, the first 24 digits can be checked as follows. At a
checkpoint $k$ write $M=p^{k+1}$ and take $i=i(k)$. For each
candidate integer $r_k$, reduce the two integers
\[
 t=pr_k-1,\qquad A_i t-p^{n_i}
\]
modulo $M$. In both cases the smaller distance to a multiple of $M$
must be at least $M/(8p)$. This is just~\eqref{U}--\eqref{V} with
denominators cleared. Selecting the smallest successful new block gives
\[
\begin{array}{r|r|r}
p&r\bmod p^{24}&\kappa\bmod p^{24}\\ \hline
2&2396744&14380472\\
3&21725348960&260704187521\\
5&1922730476625504&57681914298765121\\
7&3921253273871242400&187659978106695172001
\end{array}
\]
The finite data illustrate the algorithm. The infinite lower bound
is proved in Section 4.

\paragraph{One rectangle for many slopes.}
Fix a master sequence $(n_i)$ and take any countable family of infinite
subsequences containing $n_1$. In Theorem~\ref{rectangle} we may use
the \emph{same} real set for all these slopes, by forming real shifts
from the master sequence. Indeed each old free block between two
retained exponents fits in the new free block between them. In the
perturbation for the subsequence, also put a digit one at position
$n_j+1$ for every omitted exponent $n_j$. This restores exactly the
missing term of $\alpha/p$. These positions were previously zero
and lie in the enlarged free blocks by $n_{j+1}\ge n_j^2$.
Discard a checkpoint if one of its five required zeros was changed
this way. The retained checkpoints still have bounded gaps. Within
each interval, $d$ moves in steps of $J>5$, so one omitted exponent
spoils at most one checkpoint. For sufficiently large $d$ the
omitted exponents have gaps exceeding $2J$, so two consecutive
checkpoints there cannot both be lost. The remaining bounded range of
$d$ costs only a bounded number of positions per interval. As the
interval lengths tend to infinity, the argument across the endpoints
still applies.

\paragraph{Algebraic independence of the real parameters.}
The slope $\alpha$ is transcendental by Liouville's theorem. There are
only countably many real numbers algebraic over $\QQ(\alpha)$.
Deleting those real shifts does not change the dimension argument,
since the real digit measure is nonatomic. For each remaining shift
one may likewise delete all $p$-adic numbers algebraic over $\QQ$.
There is no need to identify real and $p$-adic fields.

\paragraph{The set of slopes.}
This elementary construction shows that the set of irrational slopes
admitting a bad pair has at least continuum cardinality, by choosing the
$n_i$ in two ways at infinitely many steps. A companion paper by the author (\emph{Zero Packing Dimension for Exceptional Slopes in the Fully Inhomogeneous $p$-Adic Littlewood Problem}) bounds that set by packing dimension zero. Neither that bound nor any homogeneous dynamics theorem enters
the lower bound~\eqref{bound}.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}